\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=24mm,top=24mm,bottom=25mm,headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,xcolor,fancyhdr,microtype}
\usepackage{hyperref}
\input{glyphtounicode}
\pdftrailerid{}
\definecolor{ink}{HTML}{183342}\definecolor{ocean}{HTML}{006C65}
\definecolor{oxide}{HTML}{A44426}\definecolor{muted}{HTML}{476372}
\definecolor{pale}{HTML}{E8F4F1}
\hypersetup{colorlinks,linkcolor=ocean,citecolor=ocean,urlcolor=ocean,pdfauthor={Daniel Kanaan}}
\newcommand{\titre}[1]{{\color{ink}\raggedright\fontsize{21}{24}\selectfont\bfseries #1\par}\vspace{2pt}
{\sffamily\color{oxide}\bfseries Daniel Kanaan\enspace\textperiodcentered\enspace Independent research\par}\vspace{4pt}}
\newcommand{\sct}[1]{\par\addvspace{7pt}{\color{ocean}\fontsize{14}{16}\selectfont\sffamily\bfseries #1\par}\nobreak}
\newcommand{\st}[1]{\par\addvspace{4pt}{\color{oxide}\sffamily\bfseries #1\par}\nobreak}
\newcommand{\boxe}[1]{\par\begingroup\setlength{\fboxsep}{9pt}\noindent\colorbox{pale}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep}\color{ink}#1\end{minipage}}\par\endgroup}
\newcounter{secpage}\newcommand{\pg}[1]{\newpage\stepcounter{secpage}\pdfbookmark[1]{#1}{s\arabic{secpage}}\sct{#1}}
\newcommand{\R}{\mathbb R}

\newcommand{\C}{\mathbb C}

\newcommand{\bib}[2]{\par\noindent\hypertarget{ref#1}{}\hangindent=2.1em\makebox[2.1em][l]{\textbf{[#1]}}#2\par}
\AtBeginDocument{\color{ink}\setlength{\abovedisplayskip}{7pt}\setlength{\belowdisplayskip}{7pt}\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{5pt}}
\hypersetup{pdftitle={Vertex splits attaining a Fibonacci count of real frameworks in dimensions d >= 3}}
\newcommand{\spc}[1]{\mathbb P^{#1}}

\newcommand{\SO}{\operatorname{SO}}

\newcommand{\rubrique}{VERTEX SPLITS}
\begin{document}
\pdfbookmark[0]{Fibonacci counts of real frameworks}{paper}
\titre{Vertex splits attaining a Fibonacci count of real frameworks in dimensions $d\ge3$}
\st{Abstract}

We determine the maximum number of regular realisations of each graph in an infinite family. Starting from the octahedron, we repeatedly split a degree-four vertex according to a binary word, then join the resulting graph to a clique of $d-3$ vertices. For each word and each $d\ge3$, the maximum for the resulting labelled graph on $N$ vertices, at a single assignment of positive edge lengths and modulo direct Euclidean motions, is
\[
           2^{N-d}F_{N-d},\qquad F_0=0,\quad F_1=1,\quad F_{j+2}=F_{j+1}+F_j.
\]
We count only injective realisations. A common choice of new lengths gives two continuations of every retained realisation and two more in an aligned state. After rescaling, the two states obey the same recurrence as a multihomogeneous degree bound. The set of maximising length vectors is open and contains a vector of pairwise distinct positive integers. At every maximum all complex roots of the specified pinned projective system are simple, real and affine. Theorem 1 is formalised in Lean.

\st{1. What the count measures}
A labelled realisation assigns a distinct point of $\R^d$ to each vertex and satisfies the prescribed positive lengths on every edge. We quotient by translations and rotations in $\SO(d)$. Reflected full-dimensional configurations count separately. A realisation is regular if the Jacobian of squared edge lengths has rank $dN-\binom{d+1}{2}$. We study graphs with that many edges and use metric to mean an edge-length assignment. A full-rank witness proves generic minimal rigidity by a nonzero minor. Let $R_d(G)$ denote the largest number of regular classes for one metric on $G$.

\st{Why real attainment matters}
The complex counts $16$, $48$, $160$ and $512$ already occur in \hyperlink{ref2}{[2, Table 5]}. A complex root count alone does not provide a set of bar lengths at which all the roots are real. We construct such lengths for every graph in the family and prove that the resulting count is sharp.

\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Spatial vertices $n$ & 6 & 7 & 8 & 9 & 10 & 11 & 12\\
\midrule
$F_{n-3}$ & 2 & 3 & 5 & 8 & 13 & 21 & 34\\
Real maximum & 16 & 48 & 160 & 512 & $1\,664$ & $5\,376$ & $17\,408$\\
\bottomrule
\end{tabular}
\end{center}
{\small Counts are per graph. Different words of the same length need not define the same graph or use the same lengths.\par}

{\small\textbf{Keywords.} Rigidity, distance geometry, vertex splitting, real roots, multihomogeneous degree, coning.\par}

\pg{1.1. From local choices to a sharp count}

Dewar, Nixon and Smith \hyperlink{ref4}{[4, Theorem 4.13]} prove a doubling bound for real vertex splits. We count the two orientations of a full-dimensional class separately. A split can give two additional real branches when its pivot and the two shared neighbours are collinear. We pair this construction with the endpoint-assignment bound of Bartzos, Emiris and Schicho \hyperlink{ref5}{[5, Theorem 3]}.

\st{The spatial family}
Start with the octahedral graph on $0,\ldots,5$, missing only $05,14,23$. Use the ordered pivot tuple
\[
                         (A,B,C,D,E)=(0,1,4,2,3).
\]
At each step read a letter $\mathsf D$ (keep the order) or $\mathsf E$ (interchange $D,E$). With this choice made, delete $AD$, introduce a new vertex $Y$ adjacent to $A,B,C,D$, and replace the tuple by $(Y,A,D,B,C)$. We write $G_w$ for the resulting graph after a word $w$ of these binary choices. Vertices are added in increasing label order. Different words may give isomorphic graphs. The triangle $(1,2,5)$ persists, since the current pivot is always outside it.

\boxe{\textbf{Theorem 1.} Let $n=6+|w|$, $d\ge3$, $N=n+d-3$ and $H=G_w*K_{d-3}$, where $*$ joins every vertex of the two parts and $K_0$ is empty. Then $H$ is minimally rigid in dimension $d$ and
\[
                         R_d(H)=2^{N-d}F_{N-d}.
\]

The set of all positive length vectors attaining this maximum is nonempty and open. It contains a vector of pairwise distinct positive integers. At every maximising positive length vector, pin $(1,2,5)$ and all poles in any compatible real frame. The projective system of Section 4 has exactly this many roots, all simple, real, affine and injective.}

For fixed $d$ the formula gives growth of order $(1+\sqrt5)^N$ by Binet's identity. This gives a lower bound on the growth rate of the maximum over all minimally rigid graphs. Optimality is asserted for each of the specified graphs.

\st{What changes at nine vertices}
At the constructed eight-vertex metric, 96 of the 160 classes have the required alignment. They give four children each, while the other 64 give two. Thus $96\cdot4+64\cdot2=512$. Doubling alone would give a lower bound of 320. The value 512 also occurs in the complex catalogue \hyperlink{ref3}{[3]}. Here the same new lengths work for all 160 parents, and the mechanism can be iterated.

\st{What is held fixed?}
Within one child graph every bar has the same length across all its realisations. The old diagonal $AD$ is no longer a bar. Its distance can vary between children, which makes the extra continuations possible. Sections 2 and 3 prove the lower bound. Sections 4 and 5 give an independent upper bound, and Section 6 lifts the construction.

\st{A distinction at ten vertices}
The value $1\,664$ in our table is a count. The graph denoted by $G_{1664}$ in \hyperlink{ref9}{[9]} (code $4894450217603$) contains a tetrahedron. Every spatial graph in Theorem 1 is $K_4$-free by Section 1.2. The theorem therefore gives no count for that tetrahedron-based graph.

\pg{1.2. Structure and earlier results}
\st{The spatial graph}
The octahedral graph has an induced link $B,D,C,E$ at $A$. A split subdivides $AD$ in the two incident faces and joins $Y$ to their opposite vertices. Its link $A,B,D,C$ has missing diagonals $AD,BC$, preserving the rule. This is the local operation $O_4$ of \hyperlink{ref16}{[16, Fig.~1]}, attributed there to Eberhard. Our rule also specifies the next ordered pivot. The spatial graph is a simple triangulation. No new $K_4$ is created, since the link is a chordless cycle.

For completeness, the octahedron is 4-connected. Delete at most three vertices of a child. If $Y$ survives, old paths using the removed edge $AD$ can use $AYD$, and at least one neighbour of $Y$ survives. If $Y$ is deleted, at most two old vertices are also deleted. The surviving old graph is at least 2-connected, so removing $AD$ cannot disconnect it. The pivot has degree four. This establishes connectivity four by induction.

\st{Octahedra and vertex splitting}
Bellido, Dedieu and Yakoubsohn \hyperlink{ref14}{[14, p.~67]} already describe eight octahedra with prescribed edge lengths, or sixteen counting reflections. Section 3 supplies an initial metric with the extra alignments needed for iteration. Emiris, Tsigaridas and Varvitsiotis \hyperlink{ref15}{[15, Theorem 6]} glue copies along a triangle. Two copies give $16^2=256$ realisations at nine vertices. Removing the shared triangle disconnects that graph, which distinguishes it from the graphs above.

Whiteley \hyperlink{ref17}{[17]} studied the preservation of independence under vertex splitting. The real doubling theorem \hyperlink{ref4}{[4, Theorem 4.13]} supplies a useful numerical comparison.

\st{Which count is being compared?}
The counts in \hyperlink{ref4}{[4]} use generic frameworks modulo all isometries. Here a regular fibre gives a local family by the inverse function theorem on a slice. For any finite collection the neighbourhoods of the common length vector can be intersected, and a generic configuration chosen in the inverse image. The branches remain distinct. At full affine span each class under all motions splits into two direct classes. Thus the general bound for triangulated spheres \hyperlink{ref4}{[4, Theorem 1.3]} translates to $2^{n-3}$ direct classes. Starting with the sixteen regular classes of Section 3 and applying \hyperlink{ref4}{[4, Theorem 4.13]} at each step gives a stronger benchmark of $16\cdot 2^{n-6}$. The ratio of our maximum to this last guarantee is $F_{n-3}/2$.

For the eight-vertex example, \hyperlink{ref1}{[1]}, \hyperlink{ref7}{[7]} and \hyperlink{ref6}{[6]} report 132, 144 and 160 real classes respectively. In particular, the value 160 was already attained in \hyperlink{ref6}{[6]}. The chain proposed in \hyperlink{ref10}{[10]} has a different graph rule and rate $2\sqrt2$. Besevic \hyperlink{ref9}{[9]} obtains $396^{1/6}$. The earlier construction \hyperlink{ref6}{[6]} gives base $640^{1/6}$.

\st{Combinatorial precedents}
The endpoint interpretation of the degree bound is due to \hyperlink{ref5}{[5, Theorem 3]}. See \hyperlink{ref18}{[18]} for planar orientations and \hyperlink{ref12}{[12, Section XVIII]} and \hyperlink{ref13}{[13, Theorem 3.1]} for related chromatic counts. For the family in \hyperlink{ref12}{[12, (18.4)--(18.10)]}, differentiating the generating function with respect to $q$ at $q=2$ gives $2(1-z)/(1+z-z^2)$, with $z$ the series variable. Section 5 computes our coefficient directly. To our knowledge, the simultaneous real attainment claimed in Theorem 1 for every word and dimension has not been established in this generality. We welcome references to any earlier treatment.
\pg{2. A split with two kinds of parent}
Suppose $A$ has precisely four neighbours $B,C,D,E$ of radial lengths $a,b,d_0,e>0$, respectively, with $a\ne b$ and $d_0\ne e$. The four edges across $\{B,C\}$ and $\{D,E\}$ have squared lengths equal to the sums of the two corresponding squared radii. Thus the spans of the two pairs of vectors from $A$ are orthogonal. In each retained parent require exactly one pair to be collinear with $A$, and the two within-pair dot products to be nonzero.

\st{Lemma 2. A common length assignment}
From $R$ distinct regular parent classes for one metric on a graph with $m$ vertices and $3m-6$ edges, suppose $L$ have $B,A,C$ collinear. Retain all old lengths except the deleted edge $AD$. Use a common $h>0$ and set
\[
 YA^2=h^2,\quad YB^2=a^2-h^2,\quad YC^2=b^2-h^2,\quad YD^2=d_0^2+h^2 .
\]
For every sufficiently small $h$ there are $R'=2R+2L$ distinct regular children near these parents, satisfying the new pivot conditions. Exactly $L'=2R$ of these children have $A,Y,D$ collinear. The same holds after interchanging $D,E$.

\st{Proof. Local measurement coordinates}
Use the triple $(A,B,D)$, noncollinear by orthogonality. Place $A$ at zero, $B$ on the positive first axis and $D$ in the first two coordinate directions with positive second component. The same gauge on the old vertices is valid in the child. Regularity makes the kernel of the old Jacobian exactly the six-dimensional space of rigid motions. The derivative in the slice is therefore square and invertible. By the analytic inverse function theorem the old squared lengths are local coordinates. Distinct parent orbits admit disjoint neighbourhoods, since one can remove translations and the remaining rotation group is compact.

Freeze all old squared lengths except $AD^2=d_0^2+2k$. Write $u,v,w,t$ for the analytic vectors from $A$ to $B,C,D,E$. By the fixed cross distances,
\[
 u\cdot w=v\cdot w=k,\quad u\cdot t=v\cdot t=0,\qquad
 W=\|w\|^2=d_0^2+2k,\quad c=w\cdot t\ne0
\]
near $k=0$. Define $w_\perp=w-ct/e^2$ and $S=\|w_\perp\|^2=W-c^2/e^2$. The deleted distance is a variable in this slice. A child's restriction to the old vertices need not satisfy the parent value of $AD^2$.

\begin{center}\includegraphics[width=.72\linewidth]{split.pdf}\end{center}
{\small\textbf{Figure 1.} Local incidence before and after splitting. Positions in this diagram carry no geometric constraints. The light edges keep their lengths.\par}

\pg{2.1. Factoring the closure equation}
Write $Y=A+hX$ and $k=h\alpha$. Subtract the $YA$ residual from the other new squared-distance residuals and divide by nonzero scalars. At fixed $h>0$ the equations become
\[
        X\cdot u=X\cdot v=h,\qquad X\cdot w=\alpha,\qquad
        X\cdot X=1. \tag{1}
\]
Indeed the new residuals for $B,C,D$ minus the one for $A$ are $2h(h-X\cdot u)$, $2h(h-X\cdot v)$ and $2h(\alpha-X\cdot w)$. Old vectors are evaluated at $k=h\alpha$. If $k=0$ and $u_0,v_0$ are collinear, the first two equations are inconsistent since $a\ne b$. If $u_0,v_0$ are independent, $w_0$ is nonzero and orthogonal to them. The linear equations then determine $X=O(h)$, contradicting the unit norm for small $h$. Thus $k\ne0$.

Proportionality of $u,v$ and their common nonzero dot product with $w$ would imply $u=v$. Consequently $u,v$ span $t^\perp$, and $c\ne0$ makes $u,v,w$ a basis. The unique solution of the three linear equations is
\[
             X=\frac{1}{\alpha}\left(w+\frac{\alpha^2-W}{c}t\right).
\]
The vector in parentheses has dot product $k$ with each of $u,v$ and $\alpha^2$ with $w$. Taking the squared norm gives
\[
 X\cdot X-1=
 \frac{e^2}{\alpha^2 c^2}
 (\alpha^2-W(h\alpha))(\alpha^2-S(h\alpha)). \tag{2}
\]
The elimination is valid for $h>0$ and $\alpha\ne0$. At zero we examine only the scalar factors, which extend analytically.

\st{Why no branch disappears into a pole}
The first factor has limiting roots $\pm d_0$. If $u_0,v_0$ are collinear, $w_0,t_0$ are independent and $0<S(0)<d_0^2$. This supplies two distinct additional limiting roots $\pm\sqrt{S(0)}$. Otherwise $w_\perp(0)=0$. Analyticity gives $S(k)\le C k^2$ locally for some $C>0$. A nonzero root of the second factor would imply $1\le Ch^2$, which is impossible for sufficiently small $h$.

Every nonzero limiting root is simple, since the partial derivative of its factor in $\alpha$ at $h=0$ is $2\alpha$. Each yields one real analytic branch by the implicit function theorem. By (1), $\alpha^2\le d_0^2+2h\alpha$, hence $(\alpha-h)^2\le d_0^2+h^2$. Thus $\alpha$ stays bounded and $k=h\alpha\to0$ uniformly. Any additional sequence has a convergent subsequence approaching one of the limiting roots. Local uniqueness and the preceding exclusion of zero rule this out.

\pg{2.2. Rank and transmission of the state}
\st{The reduced derivative}
For small fixed $h>0$ the two factors never vanish together since $W-S=c^2/e^2>0$. The derivative of the vanishing factor along the scalar variable remains nonzero by continuity. The derivative in (2) is therefore nonzero at every retained root.

More explicitly, after the frozen measurements are removed by their identity block, write the three linear equations as $G(X,\alpha)=0$ and the last as $f(X,\alpha)=0$. With $G_X$ invertible, differentiation along the solution gives
\[
 \frac{\mathrm d}{\mathrm d\alpha} f(X(\alpha),\alpha)
       = f_\alpha-f_XG_X^{-1}G_\alpha .
\]
This is the Schur complement of $G_X$ in the four-equation Jacobian. Changes from the old slice to measurements, $k=h\alpha$, $Y=A+hX$, and the residual row operations are all invertible at this fixed $h$. The child is regular.

\st{The two alternatives}
For $\alpha^2=W$ we have $X=w/\alpha$, so $A,Y,D$ are collinear. The vectors $u-hX,v-hX$ have the same nonzero dot product $-hc/\alpha$ with $t$. If collinear, they would coincide, contradicting $a\ne b$.

For $\alpha^2=S$ we have $X=w_\perp/\alpha$. The vectors $w,X$ are independent since $c\ne0$. The four new cross-edge identities follow by adding the prescribed squared radii at $Y$. Thus $u-hX,v-hX$ are orthogonal to the span of $-hX,w-hX$ and hence collinear. In either case the within-pair dot products are
\[
           h^2-h\alpha,\qquad u\cdot v-h^2 .
\]
Both are nonzero for small $h$, because $\alpha$ tends to a nonzero limit and $u_0\cdot v_0\ne0$. The new pairs have squared radii $(h^2,d_0^2+h^2)$ and $(a^2-h^2,b^2-h^2)$, positive and unequal within each pair.

The new vertex is distinct from $A$ and stays away from every other old vertex by continuity. The limiting $\alpha$ values separate children of one parent via $AD^2=d_0^2+2h\alpha$. Restriction to old vertices separates the chosen parent neighbourhoods. The new pivot has exactly the four prescribed neighbours. Taking the minimum of finitely many positive thresholds proves the lemma.\hfill$\square$

\boxe{Every parent yields two aligned children. Every aligned parent also yields two unaligned children. This gives $(R',L')=(2R+2L,2R)$.}

\pg{3. Starting and iterating the construction}
\st{The octahedral metric}
Take radii $1,2$ for neighbours $1,4$ of vertex $0$ and radii $3,4$ for neighbours $2,3$. Prescribe the four cross distances by orthogonality. For the opposite vertex $P=5$ prescribe squared distance $1024+2r^2$ to each neighbour of radius $r$. Put the pivot at zero. Choose the aligned pair with radii $i,j$ and put its vectors at $iU,\sigma jU$, $\sigma=\pm1$. In a direct orthonormal frame $(U,V,W_0)$ let $P=fU+gV$ with $g>0$. The two measurements give
\[
 \Delta=\|P\|^2-1024=-\sigma ij,\quad
 f=\frac{\Delta-i^2}{2i},\quad g=\sqrt{1024+\Delta-f^2}>31 .
\]
Indeed $2if=\Delta-i^2$ and $2\sigma jf=\Delta-j^2$. Each remaining neighbour of radius $r$ can independently be placed at
\[
 qV\pm\sqrt{r^2-q^2}W_0,\qquad q=(\Delta-r^2)/(2g).
\]
Here $|q|<r/2$ since $|\Delta|\le12$, $1\le r\le4$ and $g>31$. The two remaining vectors cannot be collinear, since simultaneous alignment would require $\Delta$ in both $\{\pm2\}$ and $\{\pm12\}$. Their dot product is nonzero by the strict dominance of the product of their $W_0$ components. All vertices are distinct.

\st{Infinitesimal check}
Fix the pivot in an infinitesimal motion. The derivative of the difference of the aligned vectors divided respectively by $i,\sigma j$ is orthogonal to $U$ by fixed lengths. Differentiating orthogonality makes it orthogonal to both independent opposite vectors as well. Hence it vanishes. Subtract a rotation to cancel the velocity of the axis, then use the remaining rotation around it to cancel the $W_0$ velocity of $P$ since $g>0$. The two differentiated distance equations give $\dot\Delta=2i\dot f=2\sigma j\dot f$, hence $\dot f=\dot\Delta=\dot g=0$. Orthogonality, distance to $P$ and fixed norm then fix each remaining vector to first order since its $W_0$ component is nonzero.

This proves regularity. The aligned pair, sign and two transverse signs give $2\cdot2\cdot4=16$ labelled classes, eight in the first state. Their direct frames distinguish them. Lemma 2 now iterates indefinitely. For the next letter of a fixed word, take one positive step below all finitely many thresholds. This gives one metric shared by the retained branches. Repeat for each letter. The construction permits different metrics for different words.
\pg{4. When a degree bound proves completeness}
Let $G$ have $N\ge d+3$ vertices, $dN-\binom{d+1}{2}$ edges and a specified $d$-clique $K$. Call the vertices outside $K$ free. Write $M(G,K)$ for the number of ways to assign every edge in $E(G)\setminus E(K)$ to one free endpoint so that each free vertex receives exactly $d$ edges. An edge with one endpoint in the clique has only one choice.

\st{Lemma 3. Saturation}
For each assignment of positive edge lengths the number of regular realisation classes is at most
\[
                        B=2^{N-d}M(G,K).
\]
If the bound is positive and attained, then the anchored projective system below has exactly those roots and no others. This statement continues to hold throughout an open neighbourhood of the metric.

\textit{Proof.} In a regular realisation the clique is affinely independent. An affine dependence $\sum_i\lambda_i p_i=0$, $\sum_i\lambda_i=0$, would yield the nontrivial edge-row dependence with weights $\lambda_i\lambda_j$ on the clique. Fix the ordered clique at prescribed coordinates compatible with its lengths. This selects exactly one representative by direct isometry, since an orthogonal map determined on a hyperplane has a unique proper extension.

For every free vertex use a complex block $[x_i:q_i:t_i]\in\spc{d+1}$ with $x_i\in\C^d$ and quadric $x_i\cdot x_i=q_it_i$. Products are bilinear. For squared lengths $s_{ij}$, an edge to anchor $p_j$ and a free edge give respectively
\[
 q_i-2p_j\cdot x_i+(p_j\cdot p_j-s_{ij})t_i=0,
 \qquad
 q_it_j+q_jt_i-2x_i\cdot x_j-s_{ij}t_it_j=0.
\]
There are $d(N-d)$ edge equations. In the affine charts $t_i=1$ the quadrics eliminate $q_i$ with invertible diagonal derivative. A kernel vector of the remaining square system extends by zero on the anchors to an infinitesimal motion. Infinitesimal Euclidean motions act faithfully on the anchors. A skew map vanishing on the $(d-1)$-dimensional difference space has rank at most one, hence zero by evenness of rank. The translation then vanishes too. By regularity these motions span the entire $\binom{d+1}{2}$-dimensional kernel. Thus only the zero motion fixes the anchors. The pinned real derivative and its complexification are invertible, giving a simple root.

Writing $H_i$ for the hyperplane variable of block $i$, the multihomogeneous degree is the coefficient of $\prod_iH_i^{d+1}$ in
\[
   \prod_{i\text{ free}} (2H_i)
   \prod_{ij\text{ free--free}} (H_i+H_j)
   \prod_{ij\text{ free--anchor}} H_i .
\]
This is $B$ by endpoint assignment \hyperlink{ref5}{[5]}. Each quadric contributes a factor two and uses one hyperplane per block, leaving exactly $d$ incident edges to be assigned to that block. Appendix A proves the required degree estimate, including for a specialised system with possible extra components.

\pg{4.1. Exhaustion and the maximising locus}
\st{Completion of Lemma 3}
Denote the original projective equations by $F$. Choose the split system $H$ of Appendix A, with the same block degrees as $F$ and with the linear factors in general position within each block. Appendix A shows that for all but finitely many complex $s$ the pencil $(1-s)F+sH$ has at most $B$ distinct projective zeros. A finite collection of simple affine roots at $s=0$ persists for small $s$, with separate neighbourhoods. Its size therefore cannot exceed $B$. Applying this to any proposed $B+1$ classes also rules out infinitely many regular classes.

If a further zero $z$ exists alongside $B$ simple roots, choose $H$ to vanish at $z$ as well, as in Appendix A.2. The point $z$ stays fixed while all $B$ simple roots continue separately. This contradicts the preceding estimate even if $z$ is singular or lies at infinity.
\st{Change of real anchor frame}
For a direct motion $x\mapsto Rx+a$ the homogeneous transformation is
\[
  (x,q,t)\longmapsto(Rx+at,\ q+2a\cdot Rx+(a\cdot a)t,\ t).
\]
Its inverse is induced by the inverse motion. It preserves the quadric and transports the edge equations with the anchors. Thus the statements about roots are independent of the chosen compatible real frame for the specified clique.

\st{All maximising metrics}
Start with any positive vector attaining $B$. Choose a representative of every direct class. At each representative restrict squared measurements to an affine slice complementary to the infinitesimal motions. The derivative is invertible. The inverse function theorem continues these representatives simultaneously near the original data. Injectivity and regularity are open. Different direct classes remain separate by compactness of the rotation group after translation is removed. The upper bound forces equality on this neighbourhood. Pulling back by coordinatewise squaring proves openness in ordinary lengths.

In Lean, \texttt{witnesses\_of\_card} uses finiteness of the quotient and a bijection with the branch index set. Consequently the maximising set defined solely by positivity and the count equals the set with explicit witnesses and exhaustion. The theorem \texttt{arbitrary\_frame} normalises those witnesses by direct motions and reapplies projective exhaustion.\hfill$\square$
\pg{5. Counting the endpoint assignments}
For $G_w$ fix $K=(1,2,5)$. Exclude the three edges of $K$ and assign edges only to free endpoints, as in Section 4. Remove the current pivot and its four edges. The remaining edges number one less than the total free capacity. Count assignments with no vertex receiving more than three edges. Each has a unique free vertex deficient by one. Let $f_i$ count those with deficit at $i$, setting $f_i=0$ at the anchors.

Restoring the pivot, exactly three of its incident edges must be assigned to it. Its fourth edge fills the deficit. Hence
\[
                M=f_B+f_C+f_D+f_E,\qquad Z=f_B+f_C.
\]
In the child with its new pivot removed, the old pivot $A$ returns with edges $AB,AC,AE$. A deficit at $A$ requires exactly two of these assigned to $A$ and the other to the former deficient vertex. A deficit anywhere else requires all three assigned to $A$. Thus
\[
          f'_A=f_B+f_C+f_E,\qquad f'_i=f_i\quad(i\ne A,Y).
\]
The new pivot tuple gives $Z'=f'_A+f'_D=M$ and $M'=Z'+f'_B+f'_C=M+Z$. Interchanging $D,E$ before the step gives the same recurrence.

At the start the free vertices other than the pivot are $3,4$. Each has two forced anchor edges and the remaining edge $34$ can receive either assignment. The initial pair of assignment counts is $(M_6,Z_6)=(2,1)$. Induction now gives
\[
 (M_n,Z_n)=(F_{n-3},F_{n-4}),\qquad
 (R_n,L_n)=2^{n-3}(M_n,Z_n).
\]
Here $R_n,L_n$ count the retained classes and their aligned subset. Lemma 3 proves exhaustion, the spatial maximum and persistence. The integer assertion follows in Section 6.2. The aligned count is a property of the constructed split metrics. An arbitrary perturbation may destroy the alignment.

\st{A check using only a terminal upper bound}
Write $(r_i,l_i)$ for the predicted numbers after $i$ splits. Suppose actual counts start at least at $(16,8)$ and satisfy only $R_{i+1}\ge2R_i+2L_i$, $L_{i+1}\ge2R_i$. A terminal bound $R_k\le r_k$ forces $R_i=r_i$ for all $i\le k$ and $L_i=l_i$ for $i<k$. Indeed both lower bounds follow by induction. A strict surplus in a total survives every later step. An earlier surplus of alignments would create a surplus in the next total. This leaves $L_k$ undetermined. The conditional implication is also formalised in \texttt{Pivot.terminal}.

\pg{6. Lifting a sharp metric to higher dimensions}
Dewar and Grasegger \hyperlink{ref8}{[8, Theorems 1.1 and 1.2]} compare generic complex counts in Euclidean and spherical geometries via coning. Dewar, Nixon and Smith \hyperlink{ref11}{[11, Proposition 4.2]} identify the real spherical maximum with that of the cone. Here we retain the edge lengths of one given real instance and specify all new lengths.

\st{The lift used for Theorem 1}
Fix a constructed spatial metric $s$ from Section 5, in squared lengths. For the lift use the current noncollinear pivot triple $(A,B,D)$ as a local coordinate gauge. The fixed triangle $(1,2,5)$ will be used for counting. Let $d>3$. Put the poles at $0$ and the $d-4$ standard basis vectors in a summand $\R^{d-4}$ of $\R^d=\R^4\oplus\R^{d-4}$. Prescribe their mutual distances. The squared distances from any old vertex to these poles are respectively $L^2$ and $L^2+1$ for each nonzero pole. Keep all old lengths. We take $L$ sufficiently large.

\textit{Proof.} Put $t=1/(4L^2)$ and parametrise the sphere of radius $L$ in $\R^4$ near the north pole by
\[
 \Phi_t(x)=
 \frac{(x,L(1-t\|x\|^2))}{1+t\|x\|^2},\qquad x\in\R^3 .
\]
Direct expansion gives $\|\Phi_t(x)\|^2=L^2$ and
\[
 \|\Phi_t(x)-\Phi_t(y)\|^2=
 \frac{\|x-y\|^2}{(1+t\|x\|^2)(1+t\|y\|^2)}.
\]
In the chart put the first anchor at zero, the second on the positive first axis and the third in the first two coordinate directions with positive second component. Keep the three remaining anchor coordinates variable. On this slice use
\[
  P_{ij}(x,t)=\|x_i-x_j\|^2-
              s_{ij}(1+t\|x_i\|^2)(1+t\|x_j\|^2)=0. \tag{3}
\]
The residuals (3) extend to $t=0$ as the spatial equations. Regularity leaves only rigid velocities. The first anchor kills translation. For the other two, $(u,0,0)$ and $(v,w,0)$ with $u,w>0$, the gauge kills both off-diagonal entries in the first column of the skew matrix and then its $(3,2)$ entry. Thus the square slice derivative is invertible. The implicit function theorem gives a common $t_0>0$ preserving all $B$ distinct injective representatives, signs and invertible derivatives for $0\le t\le t_0$. Take $L_0=(4t_0)^{-1/2}$.

 For positive $t$ a direct spherical isometry carrying two gauge-fixed representatives to each other fixes the north pole, since the first anchor has chart coordinate zero. Its remaining action is a rotation of the three chart coordinates, and the two other anchor conditions fix that rotation uniquely.

\pg{6.1. Why the number of poles is immaterial}
The pole clique is an affinely independent simplex. Fix it by a direct motion. Subtracting the squared distance to zero from that to each basis pole forces the corresponding transverse coordinate of every old point to vanish. The distance to zero then places that point on the sphere in $\R^4$. The residual direct symmetry fixing the poles pointwise is precisely $\SO(4)$. The old points have radius $L>0$ and avoid the poles. The lifted classes remain distinct.

To check rank, first remove the pole velocities by an infinitesimal rigid motion. This is possible for a simplex in any ambient dimension. After translating the first velocity to zero, differentiation of its Gram matrix says the prescribed linear map on its span has skew tangential part. Its normal part can be completed by the negative transpose to a skew map of the ambient space. With poles fixed, the linearised difference equations kill every transverse velocity and the radius equations impose tangency to the sphere.

For the first old point $q$ at the north pole with tangent velocity $v$, subtract the rotation $(v q^\top-qv^\top)/L^2$ on $\R^4$, extended by zero. It sends $q$ to $v$ since $q\cdot v=0$. The remaining $\SO(3)$ action removes the other three gauge velocities because the chart anchor triangle is noncollinear. The chart is a local diffeomorphism and (3) multiplies the true residuals by nonzero factors. Invertibility of the slice derivative therefore leaves zero velocity. Every lifted class is regular.

For $p=d-3$ poles, the new edge count is
\[
           3n-6+pn+\tbinom p2=d(n+p)-\tbinom{d+1}2 .
\]
Use the poles together with $K=(1,2,5)$ as an anchor $d$-clique. Every old free vertex has $p$ additional forced edges and capacity $3+p$. The remaining assignments are exactly those for $(G_w,K)$. The number of free blocks stays $n-3$. Lemma 3 proves completeness, including at the special pole lengths used above. The small parameter required by (3) is independent of $p$.\hfill$\square$

\st{Two roles for a triangle}
For example, after the first split, the new pivot is 6. The triangle used for the next local calculation may involve 6, whereas the fixed triangle of labels 1, 2 and 5 still belongs to the graph. The former gives coordinates for the implicit function theorem. The latter is the clique used in the endpoint-assignment recurrence. Regularity makes every triangle of a retained realisation noncollinear by the row-dependence argument of Section 4.

\pg{6.2. Distinct integer lengths and minimal rigidity}
\st{An integral vector in the maximising set}
Sections 3--6 give a positive length vector $\ell$ attaining the bound in every dimension under consideration. Let $m=|E(H)|+1$ and assign distinct residues $0\le r_e<m$ to the edges. For a positive integer $j$ put
\[
 b_e(j)=m\big(\lfloor j\ell_e\rfloor+1\big)+r_e,\qquad
 0\le\frac{b_e(j)}{mj}-\ell_e\le\frac2j .
\]
The normalised vectors converge to $\ell$, so they belong to the maximising locus for all sufficiently large $j$. A common positive dilation bijects the real classes and preserves regularity. Hence $b(j)$ is a maximising vector of positive integers, pairwise distinct by its residues. This argument imposes no bound on their largest entry.

\st{Generic minimal rigidity}
There are $dN-\binom{d+1}{2}$ edges. A regular representative gives a nonzero maximal minor of the derivative of the squared-length map. Its nonvanishing locus is dense and open. At full rank, the kernel consists precisely of the infinitesimal Euclidean motions. Indeed full rank forces full affine span. If the span has dimension $r<d$, the derivative has rank at most $rN-\binom{r+1}{2}$ by working in that span. This is too small since $N\ge d+3$.

At any such point surjectivity gives, for each edge, a velocity changing only that edge to first order. Deleting the edge leaves a nontrivial infinitesimal motion. This proves minimal rigidity at generic placements and completes Theorem 1.\hfill$\square$

\st{A small instance outside the rule}
In the octahedron remove $03$ and join the new vertex $6$ to $0,1,2,3$. Now the two shared neighbours $1,2$ are adjacent. Pinning $012$ forces the three incident edges to $6$, so $36$ goes to $3$. Each of $3,4,5$ requires one further edge from their triangle. Its two cyclic orientations give the bound $2^4\cdot2=32$. Here we use the degree argument of Section 4, which only needs the edge count and a pinned clique. A legal first split gives 48. This example explains why arbitrary edge replacements are excluded.

\pg{7. Matching the manuscript to Lean}
The accompanying Lean archive contains the full local sources. Its main theorem is \texttt{FibAffine.Canonical.paper} in \texttt{Referee.lean}. The arguments are the word $w$, a natural dimension $d$ and $3\le d$. There is no input metric, regular witness, upper bound or genericity hypothesis.

\st{Graph and motion conventions}
Paper labels $0,1,2,3,4,5$ become $5,0,1,3,4,2$. All later labels are unchanged. \texttt{Graphs} and \texttt{Fibonacci} relate the edge update to the spatial model. The clique for counting consists of internal labels $0,1,2$ and the poles. \texttt{Classes} takes the quotient of regular injective solutions by the translations and determinant-one isometries of \texttt{Normalize}. The derivative used for rank in \texttt{RankDef} is half the derivative of squared measurements. Data $q$ give squared lengths, while $\ell$ in \texttt{Maximizers} denotes ordinary lengths.

\st{Proof dependencies}
\begin{tabular}{@{}p{.28\textwidth}p{.65\textwidth}@{}}
\toprule
Part & Selected modules and proof obligations\\\midrule
Sections 2--3 & \texttt{Seed}, \texttt{Fibre}, \texttt{NoPole}, \texttt{Growth}, \texttt{SpatialFamily}. One step is common to the retained family.\\[4pt]
Sections 4--5 & \texttt{Family}, \texttt{Score}, \texttt{CanonicalBound}, \texttt{ProjectiveExact}. The exhaustiveness quantifier includes all valid projective blocks.\\[4pt]
Section 6 & \texttt{PackChart}, \texttt{PackLift}, \texttt{AllDim}, \texttt{IntegerMetric}, \texttt{Generic}. The lift preserves regularity.\\[4pt]
Theorem 1 & \texttt{TheoremOne}, \texttt{Referee}. The quotient count determines the full locus. All compatible real frames are covered.\\\bottomrule
\end{tabular}

\st{Scope of the formal verification}
The machine-checked claim is Theorem 1. The connectivity observation, historical comparisons and growth calculation are mathematical context. Lean 4.36.0 and Mathlib v4.36.0 are the external proof environment. The main theorem uses \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\st{Research direction and AI contributions}
{\small \textbf{Scientific direction.} Daniel Kanaan conceived and directed the research programme. He guided the investigation from individual examples towards a general result, insisting on a single assignment of edge lengths for all realisations counted for each graph. He called for systematic counterexample searches, changes of method when an approach failed, comparison with prior work and formal verification of the full theorem.

\textbf{AI contributions.} Under his direction, OpenAI's ChatGPT and Codex developed the mathematical constructions and proofs, wrote the Lean code and verification scripts, ran the checks, compared the results with the literature and drafted the manuscript. No independent review is claimed.\par}

\st{Reproducing the formal check}
The archive \texttt{Kanaan-Fibonacci-Lean-v1.zip} includes instructions, a dependency manifest and the build log. The recorded run checked 120 local modules and replayed 2,489 declarations in Lean's kernel using cached Mathlib dependencies. The archive has the following SHA-256 digest.
\begin{center}
{\footnotesize\ttfamily 3ceb85a3e026d332737d0495bc7797850e5076bc1ef4c1731784979d7991d11b}
\end{center}

\pg{Appendix A. A finite-dimensional proof of the bound}

We prove the two algebraic assertions used in Section 4. A pencil has at most $B$ distinct projective zeros away from finitely many parameters. We may choose the split endpoint of the pencil to keep any one prescribed zero fixed.

\st{A space of test functions}

Use one block with $k=d+2$ homogeneous coordinates for each free vertex. Write $U_i$ for the complex span of the coordinate functions of block $i$ and $S_\nu$ for the space spanned by products with exactly $\nu_i$ linear factors from each $U_i$. These are spaces of functions on the product of the vector spaces of representatives. For subspaces $A,B$, write $AB$ for the span of their pairwise products. Thus $S_{\nu+e_i}=U_i S_\nu$.

Write $F$ for the system of Section 4. Replace its equations by a system $H$ of linear forms and products of two linear forms with the same block degrees, allowing both factors to be in the same block. In each block choose an infinite list of rows $(1,t,\ldots,t^{k-1})$ at distinct complex values of $t$. Give every factor occurrence in that block its own index, including the two factors of a single quadric. Any $k$ rows are independent by polynomial interpolation. In particular any $k-1$ selected rows can be completed by an unused row. These properties survive an invertible linear change in the block.

A selection takes each single form and one factor from each product. Call it balanced if it selects $k-1$ forms in each block. Let $B$ be the number of balanced selections, counting occurrences. If a selection is unbalanced, at least one block receives $k$ or more forms, since the total is $(k-1)$ times the number of blocks.

\st{Reduction at a fixed multidegree}

Let $V\subset S_\nu$ be a subspace containing all multiples in the required degrees of the equations of $H$. Suppose $\nu_i$ exceeds the number of product equations for every $i$. We claim that $S_\nu$ is spanned modulo $V$ by at most $B$ functions.

If there are no products and one block has $k$ or more selected forms, factor $S_\nu=U_i S_{\nu-e_i}$. It follows that $S_\nu\subset V$. In the balanced case each $U_i$ is spanned by its selected forms and at most one more vector. Expanding a product leaves at most one monomial modulo $V$, obtained by using only those additional vectors.

\pg{Appendix A.1. From split equations to a pencil}

Consider a product $fg$, with $f\in U_i$ and $g\in U_j$. Replacing the product by $f$ gives a first reduction at degree $\nu$ modulo
\[
                        V+fS_{\nu-e_i}.
\]
Replacing it by $g$ gives a second reduction at degree $\nu-e_i$ modulo
\[
                  W=\{u\in S_{\nu-e_i}\mid fu\in V\}.
\]
All unchanged equations have the necessary multiples in both spaces. Multiples of $g$ in the second reduction belong to $W$ by the condition on $fg$. The first list of representatives, followed by $f$ times the second list, spans modulo $V$. Both reductions have one fewer product and retain the degree margin. Their two bounds add to the number of balanced selections. This proves the claim by induction, including $i=j$.

\st{Why the rank computation transfers}

Let $Z_s$ be the zeros of $(1-s)F+sH$. Evaluate on nonzero block representatives. Rescaling them multiplies all degree-$\nu$ evaluations at a point by the same nonzero scalar. Choose a common degree $D$ strictly larger than the number of products and at least $B+1$, and take $\nu_i=D$. Take $V$ to be the subspace given by
\[
 \left\{v\in S_\nu\ \middle|\ \exists a\in S_\nu,\ 
 v(z)=(1-s)a(z)\text{ for all }s\in\C,\ z\in Z_s\right\}.
\]
Each required multiple of $H_j$ belongs to this space because $H_j=(1-s)(H_j-F_j)$ at every zero of the pencil. The correction $a$ works simultaneously at all parameters.

Use an ordered list of coordinate products $m_1,\ldots,m_r$ spanning $S_\nu$. Repetitions are harmless. For each $m_j$ choose a decomposition into an element of $V$ and a linear combination of the at most $B$ remaining functions. Expand its correction $a_j$ in the list of products. Let $A$ be the matrix of the resulting columns. At $Z_s$, the evaluations of the columns of
\[
                             I-(1-s)A
\]
in the product list lie in the span of the evaluations of the remaining functions. Its determinant is one at $s=1$, hence nonzero except for finitely many $s$. Away from these parameters the entire image of evaluation has dimension at most $B$.

\pg{Appendix A.2. Interpolation and exclusion of extra roots}

Suppose there were $B+1$ distinct projective zeros at such a parameter. For each designated point and each other point choose one block where their representatives are not proportional. In that block a linear form vanishes at the other point and not at the designated point. For instance, take the two coordinates of a nonzero two-by-two minor of the pair and use the determinant with the other point as a linear functional.

Multiply these $B$ separators and fill the unused degrees in each block with coordinates nonzero at the designated point. The result belongs to $S_\nu$. After rescaling, the $B+1$ evaluation vectors so obtained are the coordinate vectors. This contradicts the preceding rank bound.

\st{Simple roots and one arbitrary extra point}

At a real regular pinned solution the real derivative has zero kernel. The complexified kernel is zero by real and imaginary parts. In the affine chart $t_i=1$ the additional equations for $q_i$ eliminate their own velocities. The resulting square derivative is invertible. Every finite family of distinct simple roots therefore persists on a common neighbourhood of $s=0$, and so its size is at most $B$.

Suppose $B>0$ such roots are known and let $z$ be any further projective zero of $F$. Choose a balanced selection. In each block the selected $k-1$ rows have a common nonzero null vector. An invertible change in that block carries the representative of $z$ to this null vector. Precompose all the rows in the block with the change. Every $k$ rows still span, and the transformed system $H$ vanishes at $z$. Consequently $z$ is a root throughout the pencil.

The $B$ simple roots persist and stay projectively distinct from $z$, since nonzero minors separating them from $z$ remain nonzero. We would obtain $B+1$ points at a nonexceptional parameter near zero. This argument makes no regularity or affineness assumption on $z$.

\st{Reading the certificate}

{\raggedright In the companion, \texttt{Bound.lean} proves the degree reduction. \texttt{Reduction.lean} and \texttt{Correction.lean} transfer it to the pencil. \texttt{Endpoint.lean} forces the prescribed point. \texttt{CanonicalBound.lean} instantiates the result on the actual joined graph. The final statement is \texttt{FibAffine.Canonical.paper}.\par}
\pg{References}
{\small Numbered results, tables and equations refer to the linked preprint versions where those are specified. The journal and book citations identify the published editions.\par}
\small\setlength{\parskip}{8pt}
\bib{1}{E. Bartzos, I. Z. Emiris, J. Legersk\'y and E. Tsigaridas. \href{https://arxiv.org/abs/1811.12800}{On the maximal number of real embeddings of minimally rigid graphs in $\R^2$, $\R^3$ and $S^2$}. \href{https://doi.org/10.1016/j.jsc.2019.10.015}{\emph{Journal of Symbolic Computation} \textbf{102} (2021), 189--208}. arXiv:1811.12800, Fig.~5.}
\bib{2}{G. Grasegger, C. Koutschan and E. Tsigaridas. \href{https://arxiv.org/abs/1710.08237}{Lower bounds on the number of realizations of rigid graphs}. \href{https://doi.org/10.1080/10586458.2018.1437851}{\emph{Experimental Mathematics} \textbf{29} (2020), 125--136}. arXiv:1710.08237, Table 5.}
\bib{3}{G. Grasegger. \href{https://arxiv.org/abs/2502.04736}{Explorations on the number of realizations of minimally rigid graphs}. arXiv:2502.04736. Tables 39 and 40 and Theorem 11.}
\bib{4}{S. Dewar, A. Nixon and B. Smith. \href{https://arxiv.org/abs/2602.20766v2}{The $d$-dimensional realisation number of a rigid graph}. arXiv:2602.20766v2 (2026), Theorems 1.3 and 4.13.}
\bib{5}{E. Bartzos, I. Z. Emiris and J. Schicho. \href{https://arxiv.org/abs/2005.14485}{On the multihomogeneous B\'ezout bound on the number of embeddings of minimally rigid graphs}. \href{https://doi.org/10.1007/s00200-020-00447-7}{\emph{Applicable Algebra in Engineering, Communication and Computing} \textbf{31} (2020), 325--357}. arXiv:2005.14485, Theorem 3.}
\bib{6}{D. Kanaan. \href{https://hexagonmath.org/2612.05997v2}{Regular real embeddings of three minimally rigid graphs in three dimensions}. Hexagon, preprint 2612.05997v2 (2026).}
\bib{7}{I. Besevic. \href{https://hexagonmath.org/2612.00246v2}{Lean-certified spatial realizations of $G_{160}$ (144) and $G_{1664}$ (780)}. Hexagon preprint 2612.00246v2 (2026).}
\bib{8}{S. Dewar and G. Grasegger. \href{https://doi.org/10.5802/alco.390}{The number of realisations of a rigid graph in Euclidean and spherical geometries}. \emph{Algebraic Combinatorics} 7 (2024), 1615--1645.}
\bib{9}{I. Besevic. \href{https://hexagonmath.org/2612.00798v1}{792 minimally infinitesimally rigid real embeddings of $G_{1664}$ in $\R^3$ and a formally verified $\Omega(2.70987^{|V|})$ spatial lower bound}. Preprint 2612.00798v1 (2026).}
\pg{References continued}
\bib{10}{ahrazzle. \href{https://github.com/Foundation-0/rigid-realizations/pull/23}{Propose a 64-choice tetrahedral chain and independently recheck G160}. Foundation-0, \texttt{rigid-realizations}, pull request 23. \href{https://github.com/Foundation-0/rigid-realizations/blob/5f5f9fd8934fcbf35393eea8d289f7450dc41749/notes/tetrahedral-chain/PROOF.md}{Revised proof note, 16 December 2026}.}
\bib{11}{S. Dewar, A. Nixon and B. Smith. \href{https://arxiv.org/abs/2605.18487v2}{The number of realisations of a random graph}. arXiv:2605.18487v2 (2026), Proposition 4.2.}
\bib{12}{R. Shrock and Y. Xu. \href{https://arxiv.org/abs/1201.4200}{The structure of chromatic polynomials of planar triangulation graphs and implications for chromatic zeros and asymptotic limiting quantities}. \href{https://doi.org/10.1088/1751-8113/45/21/215202}{\emph{Journal of Physics A: Mathematical and Theoretical} \textbf{45} (2012), 215202}. arXiv:1201.4200v1, Section XVIII, equations (18.4)--(18.10) and (18.16).}
\bib{13}{A. Supkar and U. Yaddanapudi. \href{https://arxiv.org/abs/2611.32684}{Schnyder woods and the chromatic polynomial}. arXiv:2611.32684 (2026), Theorem 3.1.}
\bib{14}{A. Bellido, J.-P. Dedieu and J.-C. Yakoubsohn. \href{https://doi.org/10.1007/BF02825276}{Combien existe-t-il d'octa\`edres dont les longueurs des ar\^etes sont donn\'ees?} \emph{Annali dell'Universit\`a di Ferrara, Sezione VII} \textbf{37} (1991), 65--83. \href{https://perso.math.univ-toulouse.fr/yak/files/2018/09/AUF-1991.pdf}{Author copy}.}
\bib{15}{I. Z. Emiris, E. P. Tsigaridas and A. Varvitsiotis. \href{https://doi.org/10.1007/978-1-4614-5128-0_2}{Mixed volume and distance geometry techniques for counting Euclidean embeddings of rigid graphs}. In A. Mucherino, C. Lavor, L. Liberti and N. Maculan (eds.), \emph{Distance Geometry}, Springer, New York (2013), 23--45. \href{https://ir.cwi.nl/pub/20450/20450B.pdf}{Preprint}, Theorem 6 and Fig.~1.10.}
\bib{16}{G. Brinkmann, C. Larson, J. Souffriau and N. Van Cleemput. \href{https://doi.org/10.26493/1855-3974.459.c4d}{Construction of planar 4-connected triangulations}. \emph{Ars Mathematica Contemporanea} \textbf{9} (2015), 145--149. \href{https://backoffice.biblio.ugent.be/download/7136948/7136953}{Fig.~1 and Theorem 0.1}.}
\bib{17}{W. Whiteley. \href{https://hdl.handle.net/2099/1055}{Vertex splitting in isostatic frameworks}. \emph{Structural Topology / Topologie structurale} \textbf{16} (1990), 23--30.}
\bib{18}{H. de Fraysseix and P. Ossona de Mendez. \href{https://doi.org/10.1016/S0012-365X(00)00201-6}{On topological aspects of orientations}. \emph{Discrete Mathematics} \textbf{229} (2001), 57--72.}
\end{document}